\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1.12in,top=1.10in,bottom=1.05in,headheight=14pt,headsep=19pt]{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{RGB}{27,58,82}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdftitle={Coordinate faces in a single component of a punctured hypercube},
  pdfsubject={A proof of Conjecture 1 in MathOverflow question 285963},
  pdfkeywords={hypercube, vertex deletion, coordinate faces, signed adjacency, Lean}}
\fancypagestyle{opening}{\fancyhf{}\fancyfoot[C]{\small\thepage}%
  }
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\V}{\{0,1\}^{n}}
\newcommand{\W}{\mathcal W}
\newcommand{\src}{https://github.com/blip58/karpas-hypercube/blob/45050a55bdeb97c8e12ecb0ae6eb25eac262568f/SimultaneousSubcubes.lean}
\begin{document}
\thispagestyle{opening}
\begin{center}
  {\small\scshape Research preprint \quad$\cdot$\quad 14 December 2026\par}
  \vspace{14pt}
  {\LARGE\bfseries Coordinate faces in a single component\\[3pt]
    of a punctured hypercube\par}
  \vspace{7pt}{\normalsize Contributed by Chenyang Li\par}
\end{center}
\vspace{3pt}
\begin{abstract}
If fewer than $2^{n-k}$ vertices are removed from the binary $n$-cube, one
connected component of the remaining graph contains a $k$-face in every
coordinate direction. The bound is sharp. This proves Conjecture~1 in
MathOverflow question~285963. We use $k$ weighted signed adjacency
operators to construct a nonzero group of integer functions vanishing on
the deleted vertices. Reducing the same operators modulo different
integers forces the required faces in one component fixed before the
direction is specified.
\end{abstract}

\section{The simultaneous face problem}
Let $Q_n$ have vertex set $\V$, with two vertices adjacent when they
differ in exactly one coordinate. For $J\subseteq[n]=\{1,\ldots,n\}$
and $x\in\V$, the face through $x$ in direction $J$ is
\[
  F_J(x)=\{y\in\V:y_i=x_i\text{ for every }i\notin J\}.
\]
It has $2^{|J|}$ vertices. For fixed $J$ of size $k$, the distinct
faces in direction $J$ partition the cube into $2^{n-k}$ parts. Fewer
than $2^{n-k}$ deletions therefore leave some such face intact.
The question is whether the faces for \emph{all} directions can be found
in the same component.

\begin{theorem}\label{thm:main}
Let $0\le k\le n$ and $S\subseteq\V$. If $2^k|S|<2^n$, there is a
connected component $C$ of the induced graph $Q_n-S$ such that
\[
  \text{for every }J\subseteq[n]\text{ with }|J|=k,\qquad
  F_J(x)\subseteq C\quad\text{for some }x\in C.
\]
\end{theorem}

\noindent\textit{Sharpness.} The threshold cannot be increased. Deleting all vertices whose first
$k$ coordinates are zero removes precisely $2^{n-k}$ vertices and
meets every face in direction $\{1,\ldots,k\}$ in exactly one vertex.

For $k=1$, the conclusion follows from Kotlov's theorem on bulky
subgraphs~\cite{kotlov}: in a connected subgraph, meeting both facets
perpendicular to an axis is equivalent to containing an edge in that
direction. The extension to $k$-faces was proposed in~\cite{question}.
The component here is an ordinary component of vertices. Conjecture~2
in that question instead requires a chain of intact $k$-faces meeting
along $(k-1)$-facets. We do not prove that stronger assertion.

The difficulty is the order of the quantifiers. If the operators were
chosen separately for each $J$, their nonzero witnesses might lie in
different components. We instead encode every direction in one integer
matrix, and choose a component before using any of its congruences.

\newpage
\section{Signed flips and simultaneous weights}
Write $x^i$ for the result of toggling coordinate $i$ of $x$. On the
group of integer-valued functions on $\V$, define
\[
    (\gamma_i f)(x)=(-1)^{x_1+\cdots+x_{i-1}} f(x^i).
\]
These are the coordinate terms of the signed cube adjacency matrix
used by Huang~\cite[Lemma~2.2]{huang}. For the weighted Clifford
algebra interpretation, see Mathews~\cite{mathews}. We record all the
algebra needed here.

Toggling $i$ twice restores $x$ without changing the exponent in its
sign. For $i<\ell$, toggling $i$ changes the sign for $\ell$, whereas
toggling $\ell$ does not affect the sign for $i$. Hence
\[
  \gamma_i^2=I,\qquad
  \gamma_i\gamma_\ell=-\gamma_\ell\gamma_i\quad(i\ne\ell).
\]
Given a $k\times n$ integer matrix $a$, put
$A_j=\sum_{i=1}^n a_{ji}\gamma_i$ and $q_j=\sum_{i=1}^n a_{ji}^2$.
Expansion gives the relations
\begin{equation}\label{eq:relations}
  A_j^2=q_jI,\qquad
  A_jA_\ell+A_\ell A_j=2\biggl(\sum_{i=1}^n a_{ji}a_{\ell i}\biggr)I .
\end{equation}

\begin{lemma}\label{lem:words}
Every product of the $A_j$ is an integer linear combination of the
$2^k$ ordered words $A_{j_1}\cdots A_{j_t}$ with
$1\le j_1<\cdots<j_t\le k$, including the empty word $I$.
\end{lemma}
\begin{proof}
Induct first on the length of the product and then on its number of
inversions. By~\eqref{eq:relations}, interchanging an adjacent inverted
pair gives the negative of the interchanged word plus an integer
multiple of a word shorter by two. Once the indices are nondecreasing,
any repetition gives an adjacent square, which can also be removed
by~\eqref{eq:relations}.
\end{proof}

\begin{lemma}\label{lem:weights}
A single matrix $a$ can be chosen so that for every increasing tuple
$J=(i_1,\ldots,i_k)$ there is an integer $m_J>1$ satisfying
\begin{equation}\label{eq:code}
   a_{ji}\equiv \mathbf{1}_{\{i=i_j\}}\pmod{m_J}
     \qquad(j\in[k],\ i\in[n]).
\end{equation}
\end{lemma}
\begin{proof}
Process the tuples in any order, starting with $a=0$ and $M=1$.
For the next tuple $J$, let $E_J$ have row $j$ equal to the $i_j$-th
coordinate vector. Set $m_J=1+M$ and replace
\[
  a\ \longleftarrow\ (1+M)a-ME_J,\qquad
  M\ \longleftarrow\ M(1+M),
\]
using the old values on the right. The new matrix is $E_J$ modulo
$1+M$ and agrees with the old matrix modulo $M$. All earlier moduli
divide $M$, so their congruences persist.
\end{proof}

The first lemma limits the number of conditions imposed at a deleted
vertex. The second guarantees that, modulo $m_J$, each operator $A_j$
acts as the designated signed flip $\gamma_{i_j}$. Neither argument
requires a bound on the sizes of the matrix entries.

\newpage
\section{Proof of Theorem~\ref{thm:main}}
For $k=0$ there is a surviving vertex, which suffices. Otherwise take
the weights from Lemma~\ref{lem:weights}. Define $\W$ to be the group
of integer-valued functions on the cube satisfying
\begin{equation}\label{eq:vanish}
   (Bf)(s)=0 \qquad
   (s\in S,\ B\text{ an ordered word of Lemma~\ref{lem:words}}).
\end{equation}
There are at most $2^k|S|$ homogeneous linear equations in $2^n$
unknowns. Since $2^k|S|<2^n$, there is a nonzero rational solution;
clearing denominators gives a nonzero member of $\W$. The identity
word shows that each member vanishes on $S$. Moreover,
\begin{equation}\label{eq:invariant}
   A_j\W\subseteq\W \qquad (j\in[k]),
\end{equation}
because every $BA_j$ is a linear combination of ordered words.

\paragraph{Choose the component.}
Take $f_0\in\W$ and $x_0$ with $f_0(x_0)\ne0$. Let $C$ be the
component of $x_0$ in $Q_n-S$, and let $d$ be the largest positive
integer dividing \emph{all} values $g(x)$ with $g\in\W$ and $x\in C$.
Such an integer exists: $1$ is a candidate and every candidate is at
most $|f_0(x_0)|$. Neither $C$ nor $d$ depends on a direction.

\paragraph{Choose a direction.}
List the elements of an arbitrary $k$-set as
$J=(i_1,\ldots,i_k)$ in increasing order. Set $m=m_J$. By~\eqref{eq:code},
$q_j\equiv1\pmod m$ for every $j$. Define
\[
   D_J=\{x\in C:\text{there exists }g\in\W\text{ with }dm\nmid g(x)\}.
\]
Since $dm>d$, maximality of $d$ ensures that $D_J$ is nonempty. If
$x\in D_J$ with witness $g$, then
\begin{equation}\label{eq:residue}
   q_jg(x)\equiv g(x)\not\equiv 0\pmod{dm}.
\end{equation}
Indeed, $m\mid(q_j-1)$ and $d\mid g(x)$. No coprimality assumption
on $d$ and $m$ is needed.

\paragraph{Propagate the witness.}
For any $j\in[k]$, put $h=A_jg$. By~\eqref{eq:invariant}, $h\in\W$.
Every neighbor of $x$ either belongs to $C$ or lies in $S$. Its
$h$-value is therefore divisible by $d$, and in the latter case is
zero. If $dm\mid h(x^{i_j})$, then every summand of
\[
    (A_j h)(x)=\sum_{i=1}^n a_{ji}(-1)^{x_1+\cdots+x_{i-1}}h(x^i)
\]
is divisible by $dm$: for $i\ne i_j$ use $m\mid a_{ji}$. This
contradicts $A_jh=A_j^2g=q_jg$ and~\eqref{eq:residue}. Thus
$x^{i_j}$ survives and belongs to $D_J$, with witness $h$.

The set $D_J$ is closed under all toggles in $J$. Starting at any
$x\in D_J$ and applying these toggles gives every vertex of $F_J(x)$.
Hence $F_J(x)\subseteq D_J\subseteq C$, as required.\hfill$\square$

\newpage
\section{Locality and formal verification}
\paragraph{Why the component argument is local.}
The divisibility condition only concerns values in $C$, but the
operators always act on functions defined on the \emph{whole} cube.
Setting a function to zero outside $C$ might destroy cancellation at
a deleted vertex that has neighbors in several components. The proof
uses no such restriction. It applies $A_j$ twice at a surviving vertex
and uses the vanishing of the intermediate function $h$ on $S$.

\paragraph{Formal statement.}
The accompanying Lean file proves \texttt{Subcube.one\_component}.
It chooses one surviving root before quantifying over all maps
$J:\{1,\ldots,k\}\to\{1,\ldots,n\}$, allowing repeated entries. For
each $J$ it finds a vertex $x$ reachable from the root and proves that
every vertex agreeing with $x$ outside the image of $J$ is reachable
from that same root. Injective maps give precisely the directions in
Theorem~\ref{thm:main}. The equality example on page~1 is a separate
argument in this note, not part of the cited Lean theorem.

\paragraph{Reproduction.}
The \href{\src}{pinned Lean source} imports only \texttt{Std}.
\begin{flushleft}\small
\begin{tabular}{@{}l@{\quad}l@{}}
Repository & \texttt{blip58/karpas-hypercube}\\
File & \texttt{SimultaneousSubcubes.lean}\\
Commit & \texttt{45050a55bdeb97c8e12ecb0ae6eb25eac262568f}\\
SHA-256 & \texttt{f9c3ed6a6968ad798f00fbe96d0dc33240d57b74a95633f8ee7b3ce29df32afb}
\end{tabular}
\end{flushleft}
With Lean 4.35.0, run the following in the source directory:
\begin{flushleft}\small
  \texttt{lean -{}-trust=0 -DwarningAsError=true -{}-stdin < SimultaneousSubcubes.lean}
\end{flushleft}
The main theorem's axiom report lists only \texttt{propext},
\texttt{Classical.choice}, and \texttt{Quot.sound}.

\paragraph{AI disclosure and review status.}
Chenyang Li initiated and directed the project and requested formal
verification. OpenAI ChatGPT and its research agents developed the core
proof, formalized it in Lean, and prepared this manuscript. Two independent
AI-run replays of the Lean proof passed. Human mathematical review has not
been completed. No claim of priority is made.

\end{document}